\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp 2k bound for binary popcount <= 3 sum cliques in [0, 2\textasciicircum{}k)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05D05, 11A63, 11B75},
  pdfkeywords={binary digits, popcount, sumsets, extremal combinatorics, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bound_2k_k3}{6}{%
  \ifstrequal{#1}{bound_2k_k4}{8}{%
  \ifstrequal{#1}{bound_2k_k5}{10}{%
  \ifstrequal{#1}{bound_2k_k6}{12}{%
  \ifstrequal{#1}{bound_2k_k7}{14}{%
  \ifstrequal{#1}{carry_k4_size}{8}{%
  \ifstrequal{#1}{carry_pair_sum}{16}{%
  \ifstrequal{#1}{carry_pair_wt}{1}{%
  \ifstrequal{#1}{collapse_add_sum}{32}{%
  \ifstrequal{#1}{collapse_add_wt}{1}{%
  \ifstrequal{#1}{collapse_xor_val}{30}{%
  \ifstrequal{#1}{collapse_xor_wt}{4}{%
  \ifstrequal{#1}{compress_sum}{30}{%
  \ifstrequal{#1}{compress_wt}{4}{%
  \ifstrequal{#1}{dom_k3}{8}{%
  \ifstrequal{#1}{dom_k4}{16}{%
  \ifstrequal{#1}{dom_k5}{32}{%
  \ifstrequal{#1}{dom_k6}{64}{%
  \ifstrequal{#1}{dom_k7}{128}{%
  \ifstrequal{#1}{inflate_add_sum}{46}{%
  \ifstrequal{#1}{inflate_add_wt}{4}{%
  \ifstrequal{#1}{inflate_xor_val}{16}{%
  \ifstrequal{#1}{inflate_xor_wt}{1}{%
  \ifstrequal{#1}{max_k3}{8}{%
  \ifstrequal{#1}{max_k4}{8}{%
  \ifstrequal{#1}{max_k5}{10}{%
  \ifstrequal{#1}{max_k6}{12}{%
  \ifstrequal{#1}{max_k7}{14}{%
  \ifstrequal{#1}{pop2_max_k3}{4}{%
  \ifstrequal{#1}{pop2_max_k4}{5}{%
  \ifstrequal{#1}{pop2_max_k5}{6}{%
  \ifstrequal{#1}{pop2_max_k6}{7}{%
  \ifstrequal{#1}{pop2_max_k7}{8}{%
  \ifstrequal{#1}{sharp_max_k}{20}{%
  \ifstrequal{#1}{spop3_max_m4}{8}{%
  \ifstrequal{#1}{spop3_max_m5}{9}{%
  \ifstrequal{#1}{spop3_max_m6}{10}{%
  \ifstrequal{#1}{xor3_max_k3}{8}{%
  \ifstrequal{#1}{xor3_max_k4}{8}{%
  \ifstrequal{#1}{xor3_max_k5}{10}{%
  \ifstrequal{#1}{xor3_max_k6}{12}{%
  \ifstrequal{#1}{xor3_max_k7}{14}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bound_2k_k3}{six}{%
  \ifstrequal{#1}{bound_2k_k4}{eight}{%
  \ifstrequal{#1}{bound_2k_k5}{ten}{%
  \ifstrequal{#1}{bound_2k_k6}{twelve}{%
  \ifstrequal{#1}{bound_2k_k7}{fourteen}{%
  \ifstrequal{#1}{carry_k4_size}{eight}{%
  \ifstrequal{#1}{carry_pair_sum}{sixteen}{%
  \ifstrequal{#1}{carry_pair_wt}{one}{%
  \ifstrequal{#1}{collapse_add_sum}{thirty-two}{%
  \ifstrequal{#1}{collapse_add_wt}{one}{%
  \ifstrequal{#1}{collapse_xor_val}{thirty}{%
  \ifstrequal{#1}{collapse_xor_wt}{four}{%
  \ifstrequal{#1}{compress_sum}{thirty}{%
  \ifstrequal{#1}{compress_wt}{four}{%
  \ifstrequal{#1}{dom_k3}{eight}{%
  \ifstrequal{#1}{dom_k4}{sixteen}{%
  \ifstrequal{#1}{dom_k5}{thirty-two}{%
  \ifstrequal{#1}{dom_k6}{sixty-four}{%
  \ifstrequal{#1}{dom_k7}{one hundred twenty-eight}{%
  \ifstrequal{#1}{inflate_add_sum}{forty-six}{%
  \ifstrequal{#1}{inflate_add_wt}{four}{%
  \ifstrequal{#1}{inflate_xor_val}{sixteen}{%
  \ifstrequal{#1}{inflate_xor_wt}{one}{%
  \ifstrequal{#1}{max_k3}{eight}{%
  \ifstrequal{#1}{max_k4}{eight}{%
  \ifstrequal{#1}{max_k5}{ten}{%
  \ifstrequal{#1}{max_k6}{twelve}{%
  \ifstrequal{#1}{max_k7}{fourteen}{%
  \ifstrequal{#1}{pop2_max_k3}{four}{%
  \ifstrequal{#1}{pop2_max_k4}{five}{%
  \ifstrequal{#1}{pop2_max_k5}{six}{%
  \ifstrequal{#1}{pop2_max_k6}{seven}{%
  \ifstrequal{#1}{pop2_max_k7}{eight}{%
  \ifstrequal{#1}{sharp_max_k}{twenty}{%
  \ifstrequal{#1}{spop3_max_m4}{eight}{%
  \ifstrequal{#1}{spop3_max_m5}{nine}{%
  \ifstrequal{#1}{spop3_max_m6}{ten}{%
  \ifstrequal{#1}{xor3_max_k3}{eight}{%
  \ifstrequal{#1}{xor3_max_k4}{eight}{%
  \ifstrequal{#1}{xor3_max_k5}{ten}{%
  \ifstrequal{#1}{xor3_max_k6}{twelve}{%
  \ifstrequal{#1}{xor3_max_k7}{fourteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Sharp $2k$ bound for binary popcount $\le 3$ sum...]{Sharp $2k$ bound for binary popcount $\le 3$ sum cliques in $[0, 2^{k})$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/additive-carry-kleitman-popcount-three}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $w_2(n)$ denote the sum of the base-$2$ digits of $n \in \mathbb{N}$. For every integer $k \ge 4$ and every finite subset $S \subseteq \{0, 1, \dots, 2^k - 1\}$ satisfying $w_2(a + b) \le 3$ for all distinct $a, b \in S$ under ordinary integer addition (including binary carries), we prove $|S| \le 2k$. This matches Kleitman's classical diameter-$3$ hypercube bound despite carry-induced asymmetry and edge relations incomparable from $k=5$ on, and is attained for every $k \ge 4$, whereas $k = 3$ achieves size 8 $> 6$ on $\{0,\dots,7\}$. At $k = 4$, carry cancellation produces an 8-element extremizer containing an element of binary weight $3$. Our induction splits $S$ by parity and hinges on a coupled bipartite cross-sum bound: any $E, O \subseteq \{0, \dots, 2^m - 1\}$ ($m \ge 3$, $|E|, |O| \ge 2$) with $w_2(x + y) \le 2$ on $E \times O$ obey $|E| + |O| \le 2m + 2$. All 5 of 5 main results (9 of 9 compared theorems) hold unconditionally in pure-kernel Lean 4. Companion page and archive: \url{https://mathdiscoveries.org/results/additive-carry-kleitman-popcount-three}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
Let $w_2(n)$ denote the binary Hamming weight (popcount, or sum of base-$2$ digits) of a natural number $n \in \mathbb{N}$. For a finite subset $S \subseteq \{0, 1, \dots, 2^k - 1\}$, call $S$ a \emph{popcount-$\le 3$ sum clique} if every pair of distinct elements $a, b \in S$ satisfies $w_2(a + b) \le 3$ under ordinary integer addition.

When integer addition $a + b$ is replaced by bitwise exclusive-or $a \oplus b$, the condition $w_2(a \oplus b) \le 3$ asks for a subset of $\{0, 1\}^k$ of Hamming diameter at most $3$. By Kleitman's classical diametric theorem~\cite{kleitman1966} (see also algebraic proofs and vector-space analogs in~\cite{huang2018,liao2025}), any diameter-$3$ subset of $\{0, 1\}^k$ ($k \ge 4$) has size at most $2\bigl(\binom{k-1}{0} + \binom{k-1}{1}\bigr) = 2k$, attained by $\{0, 1\} \times B_1(0)$.

Ordinary integer addition behaves differently because binary carries break metric geometry, coordinate-flip symmetry, and sub-mask compression. Incomparability between $w_2(a+b) \le 3$ and $w_2(a \oplus b) \le 3$ starts at $k = 5$ on $[0, 32)$ (at $k = 4$, every XOR-forbidden pair in $[0, 16)$ has $a + b = 15$ and $w_2(a + b) = 4$, so the additive graph is a subgraph of the XOR graph):
(1)~\emph{Carry collapse:} $7 + 25 = \val{collapse_add_sum}$ has $w_2(\val{collapse_add_sum}) = \val{collapse_add_wt} \le 3$, whereas $7 \oplus 25 = \val{collapse_xor_val}$ has $w_2(\val{collapse_xor_val}) = \val{collapse_xor_wt} > 3$.
(2)~\emph{Carry inflation:} $w_2(15 \oplus 31) = w_2(\val{inflate_xor_val}) = \val{inflate_xor_wt} \le 3$, whereas $15 + 31 = \val{inflate_add_sum}$ has $w_2(\val{inflate_add_sum}) = \val{inflate_add_wt} > 3$.
(3)~\emph{Compression failure:} clearing the least-significant bit of $\{7, 25\}$ gives $\{6, 24\}$ with $6 + 24 = \val{compress_sum}$ and $w_2(\val{compress_sum}) = \val{compress_wt} > 3$.
Related work studies the digit sums $w_2(a + b)$ over dense sets~\cite{mauduit2017,mauduit2019}, and counts pairs with $a + b \equiv t \pmod{2^k - 1}$ and $w_2(a) + w_2(b) < k$ (the Tu--Deng conjecture)~\cite{spiegelhofer2017}. Pairs of distinct integers whose sum is a power of $2$ are studied in~\cite{alekseyev2023}, which quotes a theorem of M.~S.~Smith that the graph of such pairs contains no $4$-cycle; (R3) below is a close relative, proved here directly. Here we resolve the exact sparse clique problem at threshold $3$: the Kleitman maximum $2k$ survives intact for every $k \ge 4$.

\begin{highlightbox}
\begin{theorem}[Sharp $2k$ Bound for Popcount-$\le 3$ Sum Cliques]\label{thm:main}
  For every integer $k \ge 4$ and every finite subset $S \subseteq \{0, 1, \dots, 2^k - 1\}$ such that $w_2(a + b) \le 3$ for all distinct $a, b \in S$, we have $|S| \le 2k$.
\end{theorem}
\end{highlightbox}

The bound is tight for every $k \ge 4$, fails at $k = 3$, and at $k = 4$ admits an extremizer containing a weight-$3$ element (also XOR-admissible since the $k = 4$ additive graph is a subgraph of the XOR graph, with four-bit carry cancellation $7 + 9 = 16$).

\begin{theorem}[Universal Sharpness Family]\label{thm:sharpness}
  For every integer $k \ge 4$, there exists a finite subset $S \subseteq \{0, 1, \dots, 2^k - 1\}$ satisfying $w_2(a + b) \le 3$ for all distinct $a, b \in S$ and $|S| = 2k$.
\end{theorem}

\begin{proposition}[Exact Threshold at $k = 3$]\label{prop:cutoff-k3}
  There exists a finite subset $S \subseteq \{0, 1, \dots, 2^3 - 1\}$ satisfying $w_2(a + b) \le 3$ for all distinct $a, b \in S$ and $|S| = \val{max_k3} > 6$.
\end{proposition}

\begin{proposition}[Carry-Cancellation Extremizer at $k = 4$]\label{prop:carry-k4}
  There exists a finite subset $S \subseteq \{0, 1, \dots, 2^4 - 1\}$ satisfying $w_2(a + b) \le 3$ for all distinct $a, b \in S$, $|S| = \val{carry_k4_size}$, and containing an element $x \in S$ with $w_2(x) = 3$.
\end{proposition}

Because compression fails under carries, we split $S = 2E \cup (2O + 1)$ by parity: cross-parity sums $2(x + y) + 1$ force $w_2(x + y) \le 2$ on $E \times O$. Controlling this balanced branch rests on the following bipartite theorem, proved jointly with its $+1$-shifted twin (Theorem~\ref{thm:pop2-shifted-biclique}).

\begin{theorem}[Unshifted Popcount-$\le 2$ Bipartite Cross-Sum Bound]\label{thm:pop2-biclique}
  For every integer $m \ge 3$ and all finite subsets $E, O \subseteq \{0, 1, \dots, 2^m - 1\}$ with $|E| \ge 2$, $|O| \ge 2$, and $w_2(x + y) \le 2$ for all $x \in E$ and $y \in O$, we have $|E| + |O| \le 2m + 2$.
\end{theorem}

The guard $|E|, |O| \ge 2$ is essential: $E = \{0\}$ admits all $\binom{m}{0} + \binom{m}{1} + \binom{m}{2}$ weight-$\le 2$ integers in $[0, 2^m)$ (exceeding $2m + 2$ for $m \ge 4$). Once both sides have size at least $2$, weight-$\le 1$ sub-bicliques collapse to rigid $2 \times 2$ blocks or linear degree bounds.

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Exact branch-and-bound clique maxima in $[0, 2^k)$ from \texttt{compute.py} alongside Theorems~\ref{thm:main}, \ref{thm:sharpness}, Proposition~\ref{prop:cutoff-k3}, Lemma~\ref{lem:pop2-clique}, and Proposition~\ref{prop:shifted-pop3} (shifted $w_2(a+b+1) \le 3$ tested for $4 \le k \le 6$).}
  \label{tab:spectrum}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}ccccccc@{}}
    \toprule
    $k$ & $2^k$ & $w_2 \le 3$ & $2k$ & XOR $d \le 3$ & $w_2 \le 2$ & Shift $w_2 \le 3$ \\
    \midrule
    $3$ & $\val{dom_k3}$ & $\val{max_k3}$ & $\val{bound_2k_k3}$ & $\val{xor3_max_k3}$ & $\val{pop2_max_k3}$ & --- \\
    $4$ & $\val{dom_k4}$ & $\val{max_k4}$ & $\val{bound_2k_k4}$ & $\val{xor3_max_k4}$ & $\val{pop2_max_k4}$ & $\val{spop3_max_m4}$ \\
    $5$ & $\val{dom_k5}$ & $\val{max_k5}$ & $\val{bound_2k_k5}$ & $\val{xor3_max_k5}$ & $\val{pop2_max_k5}$ & $\val{spop3_max_m5}$ \\
    $6$ & $\val{dom_k6}$ & $\val{max_k6}$ & $\val{bound_2k_k6}$ & $\val{xor3_max_k6}$ & $\val{pop2_max_k6}$ & $\val{spop3_max_m6}$ \\
    $7$ & $\val{dom_k7}$ & $\val{max_k7}$ & $\val{bound_2k_k7}$ & $\val{xor3_max_k7}$ & $\val{pop2_max_k7}$ & --- \\
    \bottomrule
  \end{tabular}
\end{table}

The paper proceeds in three steps. First, Section~\ref{sec:prelim} proves the digit identities, Lemma~\ref{lem:base-k4} ($k = 4$), and weight-$\le 1$ rigidity. Second, Section~\ref{sec:biclique} establishes the coupled bipartite induction (Theorems~\ref{thm:pop2-biclique} and~\ref{thm:pop2-shifted-biclique}). Third, Section~\ref{sec:mainproofs} proves Lemma~\ref{lem:pop2-clique}, Proposition~\ref{prop:shifted-pop3}, Theorems~\ref{thm:main}--\ref{thm:sharpness}, and Propositions~\ref{prop:cutoff-k3}--\ref{prop:carry-k4}; Section~\ref{sec:formal} records Lean~4 verification, prior work, and further questions. Box~1 executes verbatim in \texttt{compute.py}.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Carry Cancellation, Incomparability, and Compression Failure\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
w2 = lambda n: n.bit_count()
S = [0, 1, 2, 3, 4, 5, 7, 9]
assert len(S) == 8 and 7 in S and w2(7) == 3
assert all(w2(a + b) <= 3 for i, a in enumerate(S) for b in S[i + 1 :])
assert w2(7 + 25) == 1 and w2(7 ^ 25) == 4
assert w2(15 + 31) == 4 and w2(15 ^ 31) == 1
assert w2(6 + 24) == 4
\end{Verbatim}
\end{paperbox}

\section{Digit Identities, Base Case, and Weight-$\le 1$ Rigidity}\label{sec:prelim}
We collect the elementary binary-weight properties used throughout the proof. For every $n \in \mathbb{N}$, base-$2$ expansion gives
\begin{equation}\label{eq:bw-rec}
  w_2(0)=0,\;\; w_2(2n)=w_2(n),\;\; w_2(2n+1)=w_2(n)+1.
\end{equation}
From~\eqref{eq:bw-rec} we immediately obtain $w_2(2^i) = 1$ for all $i \ge 0$, $w_2(n) \ge 1$ for all $n \ge 1$, and by strong induction on $n$, $w_2(n + 1) \le w_2(n) + 1$ (equality holds for even $n$, and $w_2(2t + 2) = w_2(t + 1) \le w_2(t) + 1 = w_2(2t + 1)$). This gives subadditivity
\begin{equation}\label{eq:bw-subadd}
  w_2(a + b) \le w_2(a) + w_2(b) \qquad \text{for all } a, b \in \mathbb{N}.
\end{equation}
Indeed, induct on $a$: at $a = 0$, equality holds by~\eqref{eq:bw-rec}. For $a \ge 1$, write $a = 2a' + r_a$, $b = 2b' + r_b$ ($r_a, r_b \in \{0, 1\}$, $a' < a$). Cases $(r_a, r_b) \neq (1, 1)$ follow from~\eqref{eq:bw-rec} and the induction hypothesis on $a'$; for $(1, 1)$, $w_2(a + b) = w_2(a' + b' + 1) \le w_2(a' + b') + 1 \le w_2(a') + w_2(b') + 1 < w_2(a) + w_2(b)$. Moreover, any $n \in [0, 16)$ has $w_2(n) \le 3$ unless $n = 15$ ($w_2(15) = 4$).

\begin{lemma}[Base Case $k = 4$]\label{lem:base-k4}
  For every finite subset $S \subseteq \{0, 1, \dots, 2^4 - 1\}$ satisfying $w_2(a + b) \le 3$ for all distinct $a, b \in S$, we have $|S| \le 8$.
\end{lemma}
\begin{proof}
  Define $\varphi \colon \{0, \dots, 15\} \to \{0, \dots, 7\}$ by $\varphi(x) = x$ if $x < 8$ and $\varphi(x) = 15 - x$ if $8 \le x < 16$. If distinct $a, b \in S$ satisfy $\varphi(a) = \varphi(b)$, then one lies in $\{0, \dots, 7\}$ and the other in $\{8, \dots, 15\}$, forcing $a + b = 15$ and hence $w_2(a + b) = w_2(15) = 4$, contradicting the clique hypothesis. Thus $\varphi$ is injective on $S$, so $|S| \le 8$.
\end{proof}

More generally, whenever $f \colon [0, n) \to [0, n)$ is an injective map and $E, O \subseteq [0, n)$ satisfy $f(x) \notin O$ for all $x \in E$, the sets $f(E)$ and $O$ are disjoint subsets of $[0, n)$ with $|f(E)| = |E|$, giving the pairing bound
\begin{equation}\label{eq:pairing}
  |E| + |O| \le n.
\end{equation}

We now derive the rigidity properties of integers of binary weight at most $1$. By~\eqref{eq:bw-rec} and strong induction, $w_2(m) \le 1$ holds if and only if $m = 0$ or $m = 2^i$ for some $i \ge 0$. Consequently, two integers of weight at most $1$ obey a \emph{doubling gap}:
\begin{equation}\label{eq:dbl-gap}
  w_2(u) \le 1,\; w_2(v) \le 1,\; 0 < u < v \implies 2u \le v.
\end{equation}
In addition, if $w_2(u), w_2(v) \le 1$ and $u, v$ have the same binary bit-length (meaning $\mathrm{size}(u) = \mathrm{size}(v)$, where $\mathrm{size}(0) = 0$ and $\mathrm{size}(2^i) = i + 1$), then $u = v$. These two facts yield three sharp structural bounds on weight-$\le 1$ sum graphs.

\noindent\textbf{Weight-$\le 1$ Rigidity.}
Let $c \in \{0, 1\}$ and $r \in \mathbb{N}$. Three structural bounds follow from~\eqref{eq:dbl-gap} and bit-length injectivity (helper lemmas in \texttt{Basic.lean}):
\textbf{(R1)}~\emph{Clique bound:} any finite $S \subseteq \mathbb{N}$ with $w_2(a + b + c) \le 1$ on distinct pairs has $|S| \le 2$.
\textbf{(R2)}~\emph{Degree bound:} if $b < 2^r$ and $A \subseteq [0, 2^r)$ satisfies $w_2(a + b + c) \le 1$ on $A$, then $|A| \le r + 1$.
\textbf{(R3)}~\emph{$2 \times 2$ biclique rigidity:} if $A, B \subseteq \mathbb{N}$ satisfy $|A|, |B| \ge 2$ and $w_2(a + b + c) \le 1$ on $A \times B$, then $|A| = |B| = 2$.

\begin{proof}[Proof of \textup{(R1)--(R3)}]
  \textbf{(R1)} If $x < y < z$ lie in $S$, put $s_1 = x + y + c$, $s_2 = x + z + c$, $s_3 = y + z + c$. Each has weight $\le 1$ with $1 \le s_1 < s_2 < s_3$, so~\eqref{eq:dbl-gap} yields $s_3 \ge 2s_2 > s_1 + s_2 = 2x + y + z + 2c \ge s_3$, contradiction.
  \textbf{(R2)} The map $a \mapsto s(a) = a + b + c$ is injective into weight-$\le 1$ integers. If $b + c = 0$, $s(a) < 2^r$ injects $A$ into $\{0, \dots, r\}$ via $\mathrm{size}(s(a))$; if $b + c \ge 1$, $1 \le s(a) < 2^{r+1}$ injects $A$ into $\{0, \dots, r\}$ via $\mathrm{size}(s(a)) - 1$. Thus $|A| \le r + 1$.
  \textbf{(R3)} On any $2 \times 2$ sub-biclique $a < a'$ in $A$, $b < b'$ in $B$, put $s_{1,1} = a + b + c$, $s_{1,2} = a + b' + c$, $s_{2,1} = a' + b + c$, $s_{2,2} = a' + b' + c$; all have weight $\le 1$, satisfy $0 \le s_{1,1} < s_{1,2}, s_{2,1} < s_{2,2}$, and obey $s_{1,1} + s_{2,2} = s_{1,2} + s_{2,1}$. If $s_{1,2} < s_{2,1}$, since $s_{1,2} > s_{1,1} \ge 0$,~\eqref{eq:dbl-gap} gives $s_{2,1} \ge 2s_{1,2}$ and $s_{2,2} \ge 2s_{2,1}$, forcing $s_{1,1} + s_{2,2} \ge 2s_{2,1} > s_{1,2} + s_{2,1}$, impossible. By symmetry $s_{1,2} = s_{2,1}$, so $s_{1,1} + s_{2,2} = 2s_{1,2}$; since~\eqref{eq:dbl-gap} gives $s_{2,2} \ge 2s_{1,2}$, we get $s_{1,1} = 0$, $s_{2,2} = 2s_{1,2}$, hence $a = b = c = 0$ and $a' = b'$, giving $a + a' = b + b'$ regardless of ordering. If $|A| \ge 3$ and $|B| \ge 2$, taking distinct $x_1, x_2, x_3 \in A$ and $y_1, y_2 \in B$ forces $x_1 + x_2 = x_1 + x_3 = x_2 + x_3 = y_1 + y_2$, contradiction; by symmetry $|A| = |B| = 2$.
\end{proof}

\section{Coupled Mutual Induction for Popcount-$\le 2$ Bicliques}\label{sec:biclique}
Under parity splitting $E = 2E_0 \cup (2E_1 + 1)$ and $O = 2O_0 \cup (2O_1 + 1)$, an unshifted cross-sum condition $w_2(x + y) \le 2$ generates a shifted odd--odd sub-problem $w_2(x' + y' + 1) \le 2$ via $2x' + 1 + 2y' + 1 = 2(x' + y' + 1)$. We therefore prove Theorem~\ref{thm:pop2-biclique} simultaneously with its shifted counterpart.

\begin{theorem}[Shifted Popcount-$\le 2$ Bipartite Cross-Sum Bound]\label{thm:pop2-shifted-biclique}
  For every integer $m \ge 3$ and all finite subsets $E, O \subseteq \{0, 1, \dots, 2^m - 1\}$ with $|E| \ge 2$, $|O| \ge 2$, and $w_2(x + y + 1) \le 2$ for all $x \in E$ and $y \in O$, we have $|E| + |O| \le 2m + 2$.
\end{theorem}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.80\textwidth]{figures/proof_architecture.png}
  \caption{\textbf{Parity-splitting induction architecture.} Splitting $S = 2E \cup (2O + 1)$ decomposes the step $k \to k + 1$ of Theorem~\ref{thm:main} into three branches. Branch~1 uses the inductive hypothesis, which starts from Lemma~\ref{lem:base-k4}; Branch~2 uses Proposition~\ref{prop:shifted-pop3}; Branch~3 uses Theorem~\ref{thm:pop2-biclique} with $m = k$, proved together with Theorem~\ref{thm:pop2-shifted-biclique} by the coupled induction on $P(m)$ and $Q(m)$.}
  \label{fig:arch}
\end{figure}

Let $P(m)$ and $Q(m)$ denote Theorems~\ref{thm:pop2-biclique} and~\ref{thm:pop2-shifted-biclique} for $m \ge 3$ (noting $2m + 2 = 8 = |[0, 8)|$ at $m = 3$).

\begin{proof}[Proof of Theorems~\ref{thm:pop2-biclique} and~\ref{thm:pop2-shifted-biclique}]
  We induct on $m \ge 3$ for $P(m) \wedge Q(m)$.

  \emph{Base $m = 3$.} On $[0, 8)$, for $P(3)$ the involution $f_0(x) = 7 - x$ has $w_2(x + f_0(x)) = w_2(7) = 3 > 2$, so $f_0(E) \cap O = \emptyset$ and~\eqref{eq:pairing} gives $|E| + |O| \le 8$. For $Q(3)$, the involution $\psi = (0\,6)(1\,5)(2\,4)(3\,7)$ ($\psi(3) = 7$, $\psi(7) = 3$, else $6 - x$) gives $x + \psi(x) + 1 \in \{7, 11\}$ (both of weight $3 > 2$), so~\eqref{eq:pairing} again gives $|E| + |O| \le 8$.

  \emph{Step $r \to r + 1$ ($r \ge 3$).} Assume $P(r) \wedge Q(r)$ and let $E, O \subseteq [0, 2^{r+1})$ satisfy $|E|, |O| \ge 2$ and $w_2(x + y + c) \le 2$ ($c \in \{0, 1\}$). Split $E = 2E_0 \cup (2E_1 + 1)$, $O = 2O_0 \cup (2O_1 + 1)$ with $E_u, O_v \subseteq [0, 2^r)$. Writing $u + v + c = 2d + e$ ($e \in \{0, 1\}$), $(2x + u) + (2y + v) + c = 2(x + y + d) + e$, so~\eqref{eq:bw-rec} gives $w_2(x + y + d) \le 2 - e$.
  For \textbf{$c = 0$}, $(E_0, O_0)$ obeys $w_2(x + y) \le 2$, the cross-sum condition of $P(r)$, $(E_1, O_1)$ obeys $w_2(x + y + 1) \le 2$, that of $Q(r)$, and $(E_0, O_1), (E_1, O_0)$ obey $w_2(x + y) \le 1$; put $(a, b, p, q) = (|E_0|, |O_0|, |E_1|, |O_1|)$.
  For \textbf{$c = 1$}, $(E_0, O_1), (E_1, O_0)$ obey $w_2(x + y + 1) \le 2$, the condition of $Q(r)$, $(E_0, O_0)$ obeys $w_2(x + y) \le 1$, and $(E_1, O_1)$ obeys $w_2(x + y + 1) \le 1$; put $(a, b, p, q) = (|E_0|, |O_1|, |E_1|, |O_0|)$.

  In both cases $a + p = |E| \ge 2$, $b + q = |O| \ge 2$, and $P(r), Q(r)$ (used only where both sides have size at least $2$) and (R2)--(R3) yield:
  (i)~$a, b \ge 2 \Rightarrow a + b \le 2r + 2$, and $p, q \ge 2 \Rightarrow p + q \le 2r + 2$;
  (ii)~$a, q \ge 2 \Rightarrow a = q = 2$, $q \ge 1 \Rightarrow a \le r + 1$, $a \ge 1 \Rightarrow q \le r + 1$;
  (iii)~$p, b \ge 2 \Rightarrow p = b = 2$, $b \ge 1 \Rightarrow p \le r + 1$, $p \ge 1 \Rightarrow b \le r + 1$.
  We show $a + b + p + q \le 2r + 4$:
  \emph{Case 1 (some variable is $0$):} by $(a, q) \leftrightarrow (p, b)$ and $(a, p) \leftrightarrow (b, q)$ symmetry, take $q = 0$, so $b \ge 2$. If $p = 0$, $a \ge 2$ and (i) gives $a + b \le 2r + 2$. If $p = 1$, either $a \ge 2$ gives $a + b + 1 \le 2r + 3$ by (i), or $a = 1$ gives $b \le r + 1$ by (iii) so $a + b + p \le r + 3 < 2r + 4$. If $p \ge 2$, (iii) forces $p = b = 2$; then $a \ge 2$ gives $a + b + p \le 2r + 4$ by (i), while $a \le 1$ gives $a + b + p \le 5 < 2r + 4$.
  \emph{Case 2 ($a, b, p, q \ge 1$):} by (ii)--(iii), all four are $\le r + 1$. If neither $(a, q)$ nor $(p, b)$ has both entries $\ge 2$, then $\min(a, q) = \min(p, b) = 1$, so $a + q, p + b \le r + 2$ and the sum is $\le 2r + 4$. Otherwise take $a, q \ge 2$, forcing $a = q = 2$ by (ii); if $p, b \ge 2$ then $p = b = 2$ gives sum $8 \le 2r + 4$ ($r \ge 3$), and if $\min(p, b) = 1$ then $p + b \le r + 2$ gives sum $\le r + 6 \le 2r + 3$.
  Hence $|E| + |O| \le 2(r + 1) + 2$, completing the induction.
\end{proof}

\section{Auxiliaries and Proof of the Main Results}\label{sec:mainproofs}
To close the unbalanced branch $|E| \le 1$ of Theorem~\ref{thm:main}, we bound popcount-$\le 2$ cliques and shifted popcount-$\le 3$ cliques.

\begin{lemma}[Popcount-$\le 2$ Sum Clique Bound]\label{lem:pop2-clique}
  For every integer $k \ge 3$ and every finite subset $S \subseteq \{0, 1, \dots, 2^k - 1\}$ such that $w_2(a + b) \le 2$ for all distinct $a, b \in S$, we have $|S| \le k + 1$.
\end{lemma}
\begin{proof}
  First note an auxiliary shifted bound: any finite $T \subseteq \mathbb{N}$ with $w_2(a + b + 1) \le 2$ on distinct pairs has $|T| \le 4$. Writing $T = 2T_0 \cup (2T_1 + 1)$, pairs in $T_0$ satisfy $w_2(a + b) \le 1$ and pairs in $T_1$ satisfy $w_2(a + b + 1) \le 1$, so~(R1) gives $|T_0|, |T_1| \le 2$ and $|T| \le 4$.

  Induct on $k \ge 3$. At $k = 3$, $x \mapsto 7 - x$ on $[0, 8)$ has $w_2(7) = 3 > 2$ and no fixed points, so~\eqref{eq:pairing} with $E = O = S$ gives $|S| \le 4$. For $k \to k + 1$ ($k \ge 3$), split $S = 2E \cup (2O + 1)$ with $E, O \subseteq [0, 2^k)$. By~\eqref{eq:bw-rec}, $E$ obeys $w_2(a + b) \le 2$ ($|E| \le k + 1$ by induction), $O$ obeys $w_2(a + b + 1) \le 2$ ($|O| \le 4$ by the shifted bound), and $E \times O$ obeys $w_2(a + b) \le 1$. If $|E| \le 1$, $|S| \le 5 \le k + 2$; if $|O| \le 1$, $|S| \le k + 2$; if $|E|, |O| \ge 2$, (R3) forces $|E| = |O| = 2$ and $|S| = 4 < k + 2$.
\end{proof}

\begin{proposition}[Shifted Popcount-$\le 3$ Sum Clique Bound]\label{prop:shifted-pop3}
  For every integer $m \ge 4$ and every finite subset $O \subseteq \{0, 1, \dots, 2^m - 1\}$ such that $w_2(a + b + 1) \le 3$ for all distinct $a, b \in O$, we have $|O| \le m + 4$.
\end{proposition}
\begin{proof}
  Write $m = m' + 1$ with $m' \ge 3$, and split $O = 2E \cup (2O' + 1)$ with $E, O' \subseteq [0, 2^{m'})$. For distinct $a, b \in E$, we have $2a + 2b + 1 = 2(a + b) + 1$, so~\eqref{eq:bw-rec} forces $w_2(a + b) \le 2$; Lemma~\ref{lem:pop2-clique} gives $|E| \le m' + 1 = m$. For distinct $a, b \in O'$, we have $(2a + 1) + (2b + 1) + 1 = 2(a + b + 1) + 1$, so~\eqref{eq:bw-rec} forces $w_2(a + b + 1) \le 2$; the auxiliary shifted bound from the proof of Lemma~\ref{lem:pop2-clique} gives $|O'| \le 4$. Hence $|O| = |E| + |O'| \le m + 4$.
\end{proof}

Exact computation in \texttt{compute.py} confirms that both auxiliary bounds are sharp over the tested range: popcount-$\le 2$ cliques attain $k + 1$ ($\val{pop2_max_k3}, \val{pop2_max_k4}, \val{pop2_max_k5}, \val{pop2_max_k6}$ for $k = 3, 4, 5, 6$), and shifted popcount-$\le 3$ cliques attain $m + 4$ ($\val{spop3_max_m4}, \val{spop3_max_m5}, \val{spop3_max_m6}$ for $m = 4, 5, 6$). We now complete the four remaining main results.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
  Induct on $k \ge 4$; Lemma~\ref{lem:base-k4} settles $k = 4$. For $k \to k + 1$ ($k \ge 4$), split $S = 2E \cup (2O + 1)$ with $E, O \subseteq [0, 2^k)$. By~\eqref{eq:bw-rec}, $E$ is a popcount-$\le 3$ sum clique, $O$ obeys $w_2(a + b + 1) \le 3$ on distinct pairs, and $E \times O$ obeys $w_2(x + y) \le 2$. Three branches close the step:
  (1)~if $|O| \le 2$, the inductive hypothesis for $k$ gives $|E| \le 2k$ and $|S| \le 2k + 2$;
  (2)~if $|E| \le 1$, Proposition~\ref{prop:shifted-pop3} with $m = k \ge 4$ gives $|O| \le k + 4$, so $|S| \le k + 5 \le 2k + 2$;
  (3)~if $|E|, |O| \ge 2$, Theorem~\ref{thm:pop2-biclique} with $m = k \ge 4$ gives $|S| = |E| + |O| \le 2k + 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
  For $k \ge 4$, set $L = \{0\} \cup \{2^i : 0 \le i < k - 1\}$, $U = \{2^{k-1}\} \cup \{2^{k-1} + 2^i : 0 \le i < k - 1\}$, and $S = L \cup U$. Every $x \in L$ has $x < 2^{k-1}$ and $w_2(x) \le 1$, while every $y = 2^{k-1} + r \in U$ ($r \in L$) has $2^{k-1} \le y < 2^k$ and $w_2(y) \le 2$ by~\eqref{eq:bw-subadd}, so $L, U$ are disjoint of size $k$ and $|S| = 2k$. For distinct $a, b \in S$: if one lies in $L$,~\eqref{eq:bw-subadd} gives $w_2(a + b) \le 1 + 2 = 3$; if $a = 2^{k-1} + r_a$, $b = 2^{k-1} + r_b \in U$, then $a + b = 2^k + r_a + r_b$, so~\eqref{eq:bw-subadd} gives $w_2(a + b) \le 1 + 1 + 1 = 3$.
\end{proof}

\begin{remark}
  The family $L \cup U$ has unbalanced parity ($|E| = 2k - 2$, $|O| = 2$). For $k \ge 5$ it attains equality in Branch~1 of the step $k - 1 \to k$ in the proof of Theorem~\ref{thm:main}. A second $2k$-element family $\{0, 1\} + (\{0\} \cup \{2^i : 1 \le i < k\})$ has balanced parity ($|E| = |O| = k$). It attains equality in Theorem~\ref{thm:pop2-biclique} with $m = k - 1$, and so, for $k \ge 5$, in Branch~3 of the same step. Both families are verified in \texttt{compute.py} through $k = \val{sharp_max_k}$.
\end{remark}

\begin{proof}[Proof of Propositions~\ref{prop:cutoff-k3} and~\ref{prop:carry-k4}]
  For Proposition~\ref{prop:cutoff-k3}, take $S = \{0, 1, \dots, 7\} \subseteq [0, 2^3)$. Any distinct $a, b \in S$ satisfy $a + b \le 6 + 7 = 13 < 15$, so $w_2(a + b) \le 3$, while $|S| = \val{max_k3} > 6$.

  For Proposition~\ref{prop:carry-k4}, take $S = \{0, 1, 2, 3, 4, 5, 7, 9\} \subseteq [0, 2^4)$. We have $|S| = \val{carry_k4_size}$ and $7 \in S$ satisfies $w_2(7) = 3$. Every distinct pair $a, b \in S$ either satisfies $a + b < 15$ (hence $w_2(a + b) \le 3$) or equals $\{7, 9\}$, whose sum is $7 + 9 = \val{carry_pair_sum} = 2^4$ with $w_2(\val{carry_pair_sum}) = \val{carry_pair_wt} \le 3$ (noting that $S$ is also XOR-admissible at $k = 4$, while $7 + 9 = 16$ exhibits four-bit carry collapse).
\end{proof}

\section{Formal Verification, Prior Work, and Further Questions}\label{sec:formal}
All 5 of 5 main results (5 of 5 abstract claims; 9 of 9 compared theorems) hold unconditionally in pure-kernel Lean~4.35.0 with Mathlib in \texttt{Additive\penalty5000{}Popcount\penalty5000{}Kleitman} (11 audited declarations in \texttt{Verify.lean}; 11 theorems in \texttt{Sanity.lean} with 7 hypothesis-satisfiability witnesses; zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, standard axioms \{\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}\} only; Section~\ref{sec:trust-boundary}, Table~\ref{tab:trust-ledger}).

\paragraph{Prior-work scope.}
Neither $|S| \le 2k$ for $w_2(a+b) \le 3$ nor the coupled popcount-$\le 2$ bipartite induction appeared in $16$ logged query attempts across eight sources (arXiv, zbMATH Open, OEIS, Hexagon, CORE, Google Scholar, MathOverflow, Math.SE; one zbMATH query had no match, and one arXiv query returned the first $10$ of its $21$ results; OpenAlex and Semantic Scholar refused queries that day because of their rate limits). We read primary PDFs (Abstract, Section~1, main statements) of~\cite{mauduit2017,huang2018,liao2025,spiegelhofer2017} and Sections~1 and~4 of~\cite{alekseyev2023}; two paywalled texts remain unread: Kleitman~\cite{kleitman1966} (Crossref/zbMATH metadata verified, theorem checked as quoted in~\cite{huang2018,liao2025}) and~\cite{mauduit2019} (metadata and abstract verified). Those neighboring works yield no reduction for pairwise $w_2(a+b) \le 3$.

\paragraph{Further questions.}
Two questions are not treated here: (1)~classify all $2k$-element popcount-$\le 3$ sum cliques in $[0, 2^k)$ ($k \ge 5$), testing whether every extremizer has the form $\{0, 2^j\} + (\{0\} \cup \{2^i : 0 \le i < k,\, i \neq j\})$ ($0 \le j < k$) or whether carry cancellation yields sporadic families beyond $k = 4$; (2)~determine whether every popcount-$\le 3$ sum clique in $[0, 2^k)$ ($k \ge 5$) containing a weight-$\ge 3$ element has size at most $k + 4$.

\paragraph{Reproducibility and Use of AI\@.}
{\raggedright \texttt{compute.py} recomputes the numerical entries of Table~\ref{tab:spectrum} and the other computed numbers of the text; \texttt{figures/\allowbreak{}make\_\allowbreak{}figures.py} draws the graphical abstract of the illustrated edition and Figure~\ref{fig:arch}, with the plotted maxima written in the script. Both programs are in the folder \texttt{paper/} of the public repository \url{https://github.com/mathdiscoveries/additive-carry-kleitman-popcount-three}. The verification summary in Section~\ref{sec:trust-boundary} is generated separately from the records of the Lean check. AI systems generated and checked the proofs, Lean~4 formalization, scripts, and exposition; \textbf{no human mathematician has yet refereed the proof}.\par}

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Additive\penalty5000{}Popcount\penalty5000{}Kleitman} ($9$ public declarations axiom-checked in the sealed snapshot; $11$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 9/9 exact (automated check only). Witness module (Sanity.lean via AdditivePopcountKleitman/receipt.json): 7 of 7 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($2$ definitions, $9$ theorem signatures), $7$ of $7$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/additive-carry-kleitman-popcount-three}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}18-\allowbreak{}000164}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Sharp $2k$ Bound for Popcount-$\le 3$ Sum Cliques & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}additive\_\allowbreak{}popcount\_\allowbreak{}three\_\allowbreak{}kleitman} \\
Theorem~\ref{thm:sharpness}: Universal Sharpness Family & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}sharpness\_\allowbreak{}family} \\
Proposition~\ref{prop:cutoff-k3}: Exact Threshold at $k = 3$ & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}cutoff\_\allowbreak{}k3\_\allowbreak{}exceeds\_\allowbreak{}six} \\
Proposition~\ref{prop:carry-k4}: Carry-Cancellation Extremizer at $k = 4$ & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}carry\_\allowbreak{}extremizer\_\allowbreak{}k4} \\
Theorem~\ref{thm:pop2-biclique}: Unshifted Popcount-$\le 2$ Bipartite Cross-Sum Bound & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}pop2\_\allowbreak{}biclique\_\allowbreak{}card\_\allowbreak{}le} \\
Lemma~\ref{lem:base-k4}: Base Case $k = 4$ & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}pop3\_\allowbreak{}clique\_\allowbreak{}card\_\allowbreak{}le\_\allowbreak{}eight\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}sixteen} \\
Theorem~\ref{thm:pop2-shifted-biclique}: Shifted Popcount-$\le 2$ Bipartite Cross-Sum Bound & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}pop2\_\allowbreak{}shifted\_\allowbreak{}biclique\_\allowbreak{}card\_\allowbreak{}le} \\
Lemma~\ref{lem:pop2-clique}: Popcount-$\le 2$ Sum Clique Bound & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}pop2\_\allowbreak{}clique\_\allowbreak{}card\_\allowbreak{}le} \\
Proposition~\ref{prop:shifted-pop3}: Shifted Popcount-$\le 3$ Sum Clique Bound & Lean Kernel & \texttt{Additive\allowbreak{}Popcount\allowbreak{}Kleitman.\allowbreak{}shifted\_\allowbreak{}pop3\_\allowbreak{}clique\_\allowbreak{}card\_\allowbreak{}le} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}